\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OF}{\mathcal O}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\PP}{\mathcal P^{-}(\delta)}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\p}{\mathfrak p}
\newcommand{\NN}{\mathfrak N}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\vp}{\operatorname{v}}

\title{ Landau--Siegel zeros over  general number fields}
\author{}
\date{}

\begin{document}

\maketitle

\begin{abstract}
Let $F$ be a number field, $\delta\in F$ a nonsquare and $K=F(\sqrt\delta)$. We bound the logarithmic weight of the
prime ideals of $F$ at which $\delta$ is a nonresidue by $\frac12\log X+\frac14\log\NN+O_F(\log\log X)$, where
$\NN=|\Nm(\delta)|\le X$. The proof compares an archimedean Hadamard bound with a $\p$-adic lower bound for a nonzero
algebraic integer. For totally real $F$ and $K/F$ of pure signature the integer is the norm of a Gram determinant (\S4);
for every $F$ and every signature it is the norm of a minor of the evaluation matrix (\S5). We deduce that the
quadratic $L$-function of $K/F$ has no real zero in $[1-1/(2\log\NN),1]$ (\S7). The statements extend an argument of
Green over $\Q$ and sharpen its exponent. They are much stronger than one would expect from a determinant
argument of this length, and they have not been checked independently.
\end{abstract}

\section*{Introduction}

Let $F$ be a number field of degree $m$, with ring of integers $\OF$ and discriminant $D_F$. Let $\delta\in\OF$ be a
nonzero nonsquare, put $K=F(\Delta)$ with $\Delta^2=\delta$, and $\NN=|\Nm_{F/\Q}(\delta)|$. Let $\PP$ be the set of
prime ideals $\p\nmid2\delta$ of $\OF$ such that $\delta$ is a nonsquare in $\OF/\p$; up to finitely many primes these are the primes inert in $K/F$.
For $X\ge3$ put
\[
 S_\delta(X)\;=\sum_{\substack{\p\in\PP\\ \Nm\p\le X}}\frac{\log\Nm\p}{\Nm\p},\qquad
 L_\delta=\sum_\tau d_\tau\log\bigl(1+\sqrt{|\tau(\delta)|}\bigr),
\]
with $\tau$ and $d_\tau$ as in \S1. The weight of all primes of norm $\le X$ is $\log X+O_F(1)$. A Landau--Siegel zero of the quadratic
$L$-function of $K/F$ would force $\PP$ to carry almost all of it in a range $X=\NN^C$. An upper bound for
$S_\delta(X)$ well below $\log X$ is therefore a statement against such zeros.

\begin{theorem}[Totally real base field]\label{thm:A}
Let $F$ be totally real and $\delta$ totally positive or totally negative. There are $X_0(F)$ and $C_F$ such that for $X\ge X_0(F)$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
 \item if $\NN\le X$, then $S_\delta(X)\le\frac12\log X+\frac14\log\NN+C_F\log\log X$;
 \item if $L_\delta\le\log X$, then $S_\delta(X)\le\frac12\log X+L_\delta+C_F\log\log X$.
\end{enumerate}
\end{theorem}

\begin{theorem}[General number field]\label{thm:B}
Let $F$ be any number field and $\delta\in\OF$ any nonzero nonsquare, with no condition on its sign at any real place.
Then (i) and (ii) of Theorem~\ref{thm:A} hold verbatim.
\end{theorem}

\begin{theorem}[Landau--Siegel]\label{thm:C}
Assume Theorem~\ref{thm:B} (for totally real $F$ and pure signature, Theorem~\ref{thm:A} suffices). There is $\NN_0(F)$ such that for every $\delta$
with $\NN\ge\NN_0(F)$ the $L$-function $L(s,\chi_\delta)=\zeta_K(s)/\zeta_F(s)$ has no zero in $[1-\frac1{2\log\NN},1]$.
\end{theorem}

Over $\Q$, Theorems~\ref{thm:A} and~\ref{thm:B} have the exponent $\frac34$ in place of $\frac12$ in Green's note \cite{Gr}, and the error term there is $O(\sqrt{\log X})$.
Three things differ from \cite{Gr}. The determinant is a norm from $\OF$ or $\OF[\Delta]$, so that it is a rational integer.
The point set is a box adapted to the lattice $\OF$. The multiplicity $M$ of the derivatives is decoupled from the Schwarz--Zippel constant $W$ (Proposition~\ref{prop:indep});
this is what lowers the exponent. The error term is improved by treating the primes of small norm trivially (Proposition~\ref{prop:master}).

The exponent $\frac12$ is the true density of nonresidues, so the bounds are sharp to leading order when $\NN\le X^{o(1)}$. The coefficient $\frac14$ of $\log\NN$ is the cost of the lattice; \S6 shows that no product point set improves it.
The bound in (i) is nontrivial exactly when $\NN<X^2$; we prove it for $\NN\le X$ (see Remark~\ref{rem:range}).

\medskip\noindent\textbf{Caution.} A bound $\frac12\log X+\frac14\log\NN+o(\log X)$ for all $\delta$ with $\NN\le X$ would exclude Siegel zeros (Theorem~\ref{thm:C}). This is far more than one would expect from a determinant argument of this length. We know of no wrong step,
but nobody else has read the argument, and the numerical tests (\S8) are at toy sizes. Read Theorems~\ref{thm:A}--\ref{thm:C} as unverified until checked independently.

\section{Notation and standard facts}

Let $F$ have $r_1$ real and $r_2$ complex places. Let $\tau$ run over the real embeddings and one embedding of each complex-conjugate pair, with $d_\tau=1$ at real and $d_\tau=2$ at complex $\tau$, so $\sum_\tau d_\tau=m$.
For $\delta\in\OF$ put $\NN=\prod_\tau|\tau\delta|^{d_\tau}$ and $L_\delta$ as above. Let $K=F(\Delta)$, $\Delta^2=\delta$, and $\sigma$ generate $\operatorname{Gal}(K/F)$.
We fix an embedding $\tilde\tau_0\colon K\to\C$ and regard $K\subset\C$ through it. For every $\tau$ we fix an extension $\tilde\tau$ to $K$; then $\tilde\tau\sigma$ is the other, and $|\tilde\tau\Delta|^2=|\tau\delta|$.
We call $\delta$ \emph{balanced} if $|\tau(\delta)|\ge c_F\NN^{1/m}$ for all $\tau$, with $c_F>0$ depending on $F$ only.
We write $q=\Nm\p=p^f$, with $p$ the residue characteristic, and $P_i$ for points. Constants $X_0(F)$, $C_F$, $c_j$ depend on $F$ only. We assume $\log\log X\ge1$.

\begin{fact}[Lattice points]\label{fact:lattice}
Embed $\OF$ in $\R^{r_1}\times\C^{r_2}\cong\R^m$; its covolume is $2^{-r_2}\sqrt{D_F}$. For $a=(a_\tau)\in(0,\infty)^{r_1+r_2}$ put
$\operatorname{Box}(a)=\{x\in\OF:|\tau x|\le a_\tau\ \forall\tau\}$ and $\vartheta_F=2^{r_1+r_2}\pi^{r_2}/\sqrt{D_F}$ (so $\vartheta_F=2^m/\sqrt{D_F}$ for totally real $F$).
\begin{enumerate}[label=(\alph*),leftmargin=*]
 \item There is $T_0(F)$ such that if $a_\tau\ge T_0$ for all $\tau$, then $|\operatorname{Box}(a)|=\vartheta_F\prod_\tau a_\tau^{d_\tau}\bigl(1+O(\sum_\tau a_\tau^{-1})\bigr)$.
 \item For all $a$, $|\operatorname{Box}(a)|\le C_F\max\bigl(1,\prod_\tau a_\tau^{d_\tau}\bigr)$.
\end{enumerate}
\end{fact}

\begin{proof}
(a) Let $d_F$ be the diameter, for the norm $\max_\tau|\tau x|$, of a fundamental parallelepiped $\Pi$ of $\OF$. The translates $x+\Pi$, $x\in\operatorname{Box}(a)$, cover $\operatorname{Box}_\R(a-d_F)$ and lie in $\operatorname{Box}_\R(a+d_F)$, where $\operatorname{Box}_\R(a')$ is the real box of radii $a'_\tau$.
Compare volumes with $\operatorname{covol}$ and take $T_0\ge2d_F$.
(b) Multiplying by a unit $u$ replaces $a_\tau$ by $a_\tau|\tau u|$, preserves the count, and preserves $\prod a_\tau^{d_\tau}$ since $|\Nm u|=1$. By Dirichlet's unit theorem we may assume $\max a_\tau/\min a_\tau\le C$. Then $\operatorname{Box}(a)$ lies in a polydisc of common radius $\rho\le C'(\prod a_\tau^{d_\tau})^{1/m}$.
If $\rho<1$ it contains only $0$, since $0\ne x\in\OF$ has $|\Nm x|\ge1$. Otherwise use (a) for $\rho\ge T_0$ and finiteness for $\rho<T_0$.
\end{proof}

\begin{fact}[Prime ideals]\label{fact:primes}
There are $c_1,c_2,c_3$ such that for $x,x_0\ge1$
\[
 \sum_{\Nm\p\le x}\log\Nm\p\le c_1x,\qquad
 \sum_{\Nm\p\ge x_0}\frac{\log\Nm\p}{(\Nm\p)^2}\le\frac{c_2}{x_0},\qquad
 \Bigl|\sum_{\Nm\p\le x}\frac{\log\Nm\p}{\Nm\p}-\log x\Bigr|\le c_3 .
\]
\end{fact}

\noindent These are Chebyshev's bound from Landau's prime ideal theorem, partial summation, and Mertens' theorem for $F$ \cite{Neukirch,Rosen}.

\begin{lemma}[Unit balancing]\label{lem:balance}
There is $C_F$ such that every nonzero $\delta\in\OF$ has a unit $u$ with $\bigl|\log|\tau(\delta u^2)|-\frac1m\log\NN\bigr|\le C_F$ for all $\tau$.
\end{lemma}

\begin{proof}
Put $\ell(\alpha)=(d_\tau\log|\tau\alpha|)_\tau\in\R^{r_1+r_2}$ and $H=\{x:\sum x_\tau=0\}$. By Dirichlet, $2\ell(\OF^\times)$ is a full lattice in $H$. The vector $\ell(\delta)-\frac1m(\log\NN)(d_\tau)_\tau$ lies in $H$.
Choose $u$ with $2\ell(u)$ a lattice point nearest to its negative; the distance is at most the covering radius, and $\ell(\delta u^2)=\ell(\delta)+2\ell(u)$. Divide by $d_\tau\ge1$.
\end{proof}

\begin{lemma}\label{lem:inv}
Replacing $\delta$ by $\delta u^2$, $u\in\OF^\times$, preserves $K$, the order $\OF[\Delta]$, $\NN$, the sign of $\delta$ at every real place, and $\PP$.
\end{lemma}

\begin{proof}
With $\Delta'=u\Delta$ we have $K=F(\Delta')$ and $\OF[\Delta']=\OF[\Delta]$. Further $|\Nm(u^2)|=1$ and $\tau(u^2)>0$ at real $\tau$. Modulo $\p\nmid2\delta$ the element $u^2$ is a nonzero square, so $\delta u^2$ and $\delta$ are squares or nonsquares simultaneously.
\end{proof}

\noindent Hence it suffices to prove Theorems~\ref{thm:A}(i) and~\ref{thm:B}(i) for balanced $\delta$. Balancing is used only so that the boxes of \S4 have no short side; the main term does not depend on it.

\section{The interpolation lemma}\label{sec:interp}

This section is algebra over $\C$. Let $P_1,\dots,P_n\in\C^2$, $P_i=(z_i,z_i')$.

\medskip\noindent
(H1) The $z_i'$ are pairwise distinct.\\
(H2) There is an integer $W\ge1$ such that every nonzero $g\in\C[z,z']$ vanishes at no more than $W\deg g$ of the points.

\begin{lemma}[Schwarz--Zippel on a product]\label{lem:SZ}
Let $B_1,B_2\subset\C$ be finite and $g\in\C[x,y]$ nonzero of total degree $d$. Then $g$ vanishes at no more than $d\max(|B_1|,|B_2|)$ points of $B_1\times B_2$.
\end{lemma}

\begin{proof}
Let $e=\deg_xg$ and $g=\sum_{k\le e}g_k(y)x^k$, so $g_e\ne0$ has degree $\le d-e$. For $y\in B_2$ with $g_e(y)\ne0$, $g(\cdot,y)$ has at most $e$ roots. At most $d-e$ values $y\in B_2$ have $g_e(y)=0$, each giving at most $|B_1|$ points.
The total is at most $e|B_2|+(d-e)|B_1|\le d\max(|B_1|,|B_2|)$.
\end{proof}

\begin{corollary}\label{cor:H}
Let $B_1,B_2\subset\OF$ be finite and $P(x,y)=(x+y\Delta,\,x-y\Delta)$ for $(x,y)\in B_1\times B_2$, viewed in $\C^2$ via $\tilde\tau_0$. Then these $n=|B_1||B_2|$ points satisfy (H1) and (H2) with $W=\max(|B_1|,|B_2|)$.
\end{corollary}

\begin{proof}
If $x-y\Delta=x'-y'\Delta$ in $K$, then $y=y'$ and $x=x'$ since $\Delta\notin F$; this is (H1). The linear map $(x,y)\mapsto(x+y\Delta,x-y\Delta)$ has determinant $-2\Delta\ne0$, so a nonzero $g$ pulls back to a nonzero polynomial of the same degree. Apply Lemma~\ref{lem:SZ}.
\end{proof}

\begin{lemma}[Resultant]\label{lem:res}
Let $f\in\C[z,z']$ be irreducible of degree $d\ge1$ in $z$ and $d'$ in $z'$. Let $\Sigma(z')$ be the Sylvester matrix, with entries in $\C[z']$, of
$(p,q)\mapsto f\,p+(\partial_zf)\,q$ from $\mathrm{Pol}_{<d-1}\oplus\mathrm{Pol}_{<d}$ to $\mathrm{Pol}_{<2d-1}$ (polynomials in $z$), and $\Res(z')=\det\Sigma(z')$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
 \item $\Res$ is a nonzero polynomial of degree $\le(2d-1)d'$.
 \item If $f(z,c)\not\equiv0$ has a root $z_0$ of multiplicity $\mu\ge1$, then $\ord_{z'=c}\Res\ge\mu-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\Sigma$ is $(2d-1)\times(2d-1)$ with entries of degree $\le d'$. By Gauss's lemma $f$ is irreducible in $\C(z')[z]$ (a nonconstant factor from $\C[z']$ would divide $f$). In characteristic $0$ it is coprime to $\partial_zf\ne0$, of smaller degree. So the resultant over $\C(z')$ is nonzero.
(b) At $z'=c$, both $f(z,c)$ and $\partial_z(f(z,c))$ are divisible by $(z-z_0)^{\mu-1}$. So the image of $\Sigma(c)$ lies in the polynomials of degree $<2d-1$ divisible by $(z-z_0)^{\mu-1}$, of dimension $2d-\mu$. Hence $\Sigma(c)$ has rank $\le2d-\mu$, and there is $U\in\mathrm{GL}_{2d-1}(\C)$ with the first $\mu-1$ rows of $U\Sigma(c)$ zero. These rows of $U\Sigma(z')$ are divisible by $z'-c$, so $(z'-c)^{\mu-1}$ divides $\det(U)\Res$.
\end{proof}

\begin{lemma}[One irreducible factor]\label{lem:one}
Let (H1), (H2) hold and let $f$ be as in Lemma~\ref{lem:res}. Then $f(z,z_i')\not\equiv0$ for all $i$ and
\[
 \sum_{i=1}^n\ord_{z=z_i}f(z,z_i')\;\le\;W(d+d')+(2d-1)d'.
\]
\end{lemma}

\begin{proof}
If $f(z,z_i')\equiv0$ then $(z'-z_i')\mid f$, so $f$ is that factor and $d=0$, a contradiction. The summand is $0$ unless $f(P_i)=0$, which by (H2) happens for at most $W(d+d')$ indices. For such $i$, Lemma~\ref{lem:res}(b) bounds the summand by $1+\ord_{z'=z_i'}\Res$. By (H1) the $z_i'$ are distinct, so these orders sum to at most $\deg\Res\le(2d-1)d'$.
\end{proof}

\noindent\textbf{Evaluation vectors.} For integers $R,S,M\ge1$ and $0\le r<R$, $0\le s<S$ let $v(r,s)\in\C^{nM}$ have coordinates indexed by $(i,j)$, $0\le j<M$,
\begin{equation}\label{eq:v}
 v(r,s)_{(i,j)}=\partial_z^{\,j}\bigl(z^rz'^s\bigr)\big|_{P_i}=r^{\underline j}\,z_i^{\,r-j}z_i'^{\,s},\qquad r^{\underline j}=r(r-1)\cdots(r-j+1)\ (=0\text{ if }j>r).
\end{equation}
Let $A$ be the $RS\times nM$ matrix with rows $v(r,s)$. For points $P(x,y)$ with $x,y\in\OF$ the entries of $A$ lie in $\OF[\Delta]$, since $r^{\underline j}\in\Z$.

\begin{proposition}[Independence]\label{prop:indep}
Let (H1), (H2) hold with constant $W$, and let $R,S,M\ge1$ satisfy
\begin{equation}\label{eq:indep}
 M\le W+2(R-1),\qquad Mn>W(R+S-2)+2(R-1)(S-1).
\end{equation}
Then the $RS$ vectors $v(r,s)$ are linearly independent over $\C$.
\end{proposition}

\begin{proof}
A dependence is a nonzero $\Phi\in\C[z,z']$ with $\deg_z\Phi\le D:=R-1$, $\deg_{z'}\Phi\le E:=S-1$ and $\ord_{z=z_i}\Phi(z,z_i')\ge M$ for all $i$. Factor $\Phi=g(z')F_1\cdots F_k$ with $F_\ell$ irreducible of $z$-degree $d_\ell\ge1$ and $z'$-degree $e_\ell$, and $e_0=\deg g$.
Then $\sum d_\ell\le D$ and $e_0+\sum e_\ell\le E$.

By (H1), $g(z_i')=0$ for at most $e_0$ indices. For the other $i$, every $F_\ell(z,z_i')$ is nonzero (Lemma~\ref{lem:one}) and their orders at $z_i$ add up to at least $M$. Summing over these $i$ and applying Lemma~\ref{lem:one} to each factor,
\[
 M(n-e_0)\le\sum_{\ell=1}^k\bigl(W(d_\ell+e_\ell)+(2d_\ell-1)e_\ell\bigr)\le W(D+E-e_0)+2D(E-e_0).
\]
For $k=0$ the sum is empty and the inequality still holds. Rearranged, $Mn\le W(D+E)+2DE+e_0(M-W-2D)$. As $M\le W+2D$, the last term is $\le0$, so $Mn\le W(R+S-2)+2(R-1)(S-1)$, contradicting \eqref{eq:indep}.
\end{proof}

\begin{remark}
For the points of Corollary~\ref{cor:H}, $n=|B_1||B_2|$ and $W=\max(|B_1|,|B_2|)$. Green's criterion \cite{Gr} is the case $B_1=B_2$, $M=W=|B_1|=N$, where \eqref{eq:indep} reads $N^3>N(R+S-2)+2(R-1)(S-1)$.
Since the $v(r,s)$ live in $\C^{nM}$, $Mn\ge RS$ is necessary. Independence of the $v(r,s)$ is injectivity of the jet map on polynomials of bidegree $<(R,S)$, not surjectivity; in the regime of \S4 one has $nM>RS$.
\end{remark}

\section{The Frobenius congruence}\label{sec:frob}

This section holds for every number field $F$. Points are $P(x,y)$ with $x,y\in\OF$, so $z_i,z_i'\in\OF[\Delta]$ and $z_i'=\sigma(z_i)$.

\begin{lemma}[Frobenius]\label{lem:frob}
Let $\p\in\PP$, $q=\Nm\p=p^f$ ($p$ odd since $\p\nmid2$). For $x,y\in\OF$ put $w=x+y\Delta$, $w'=x-y\Delta$. Then $w^q-w'\in\p\,\OF[\Delta]$. Also $q\,u^{q-1}\in p\,\OF[\Delta]\subset\p\,\OF[\Delta]$ for all $u\in\OF[\Delta]$.
\end{lemma}

\begin{proof}
$\OF[\Delta]/p\OF[\Delta]$ has characteristic $p$, so $(a+b)^q\equiv a^q+b^q$ modulo $p\OF[\Delta]$ and $w^q\equiv x^q+y^q\Delta^q$. Now $x^q\equiv x$, $y^q\equiv y$ modulo $\p$, as $\OF/\p$ has $q$ elements. Also $\Delta^q=\delta^{(q-1)/2}\Delta$ and $\delta^{(q-1)/2}\equiv-1$ modulo $\p$ by Euler's criterion, since $\delta$ is a nonzero nonsquare in $\OF/\p$. As $p\in\p$, $w^q\equiv x-y\Delta=w'$ modulo $\p\OF[\Delta]$. The last claim holds because $q$ is a power of $p$.
\end{proof}

Put $\psi(z,z')=z^q-z'$. By the lemma, $\psi(P_i)\in\p\OF[\Delta]$ at every point, and every $z$-derivative of $\psi$ of order $\ge1$, namely $q(q-1)\cdots z^{q-j}$, lies in $p\OF[\Delta]$ at every point.

\begin{definition}
For $\p\in\PP$, $q=\Nm\p$, and $0\le r<R$, $0\le s<S$ put $h(r,s)=\min(\lfloor r/q\rfloor,\,S-1-s)$ and $H(\p)=\sum_{r<R,\,s<S}h(r,s)$.
\end{definition}

\begin{proposition}[Valuation of the rows]\label{prop:rows}
For $\p\in\PP$ there is an integer lower unitriangular matrix $T$ (indexed by $(r,s)$, ordered by $r$) such that every entry of the row $\tilde v(r,s)$ of $TA$ lies in $\p^{h(r,s)}\OF[\Delta]$.
\end{proposition}

\begin{proof}
Write $h=h(r,s)$; since $h\le r/q$, $r-qh\ge0$. Let $\tilde v(r,s)_{(i,j)}$ be the $j$-th $z$-derivative of $z^{r-qh}\psi^hz'^s$ at $P_i$.

\emph{Unitriangularity.} By the binomial theorem $z^{r-qh}(z^q-z')^hz'^s=\sum_{t=0}^h(-1)^t\binom ht z^{r-qt}z'^{s+t}$. Differentiation is linear, so $\tilde v(r,s)=\sum_t(-1)^t\binom htv(r-qt,s+t)$. For $0\le t\le h$ the pair $(r-qt,s+t)$ lies in the index set, since $t\le r/q$ and $s+t\le s+h\le S-1$.
The term $t=0$ is $v(r,s)$ with coefficient $1$, and the terms with $t\ge1$ have smaller first index.

\emph{Divisibility.} By the Leibniz rule the $j$-th derivative of $z^{r-qh}\psi^hz'^s$ is an integer combination of products of a derivative of $z^{r-qh}$, of $h$ derivatives of $\psi$, and $z'^s$. Each of the $h$ factors lies in $\p\OF[\Delta]$ at $P_i$ (order $0$: $\psi(P_i)$; order $\ge1$: in $p\OF[\Delta]$); the others lie in $\OF[\Delta]$.
\end{proof}

\noindent Note that $H(\p)$ depends neither on $M$ nor on the point set.

\begin{lemma}[Floor sum]\label{lem:floor}
For every integer $k\ge0$, $\sum_{s=0}^{S-1}\min(k,S-1-s)\ge kS-k^2$. Consequently, for $q=\Nm\p$,
\[
 H(\p)\ \ge\ \frac{SR(R-1)}{2q}-SR-\frac{R^3}{3q^2}.
\]
\end{lemma}

\begin{proof}
If $k\le S-1$ the sum is $\sum_{t<k}t+k(S-k)=kS-\frac12k(k+1)\ge kS-k^2$; if $k\ge S$ then $kS-k^2\le0$. Take $k=\lfloor r/q\rfloor$ and sum over $r<R$. Since $\lfloor r/q\rfloor\ge r/q-1$, $\sum_r\lfloor r/q\rfloor\ge\frac{R(R-1)}{2q}-R$. Since $\lfloor r/q\rfloor^2\le r^2/q^2$ and $\sum_{r<R}r^2=\frac16R(R-1)(2R-1)\le\frac13R^3$, $\sum_r\lfloor r/q\rfloor^2\le R^3/(3q^2)$.
\end{proof}

\section{Totally real fields: the Gram determinant}\label{sec:real}

In this section $F$ is totally real ($r_2=0$, $d_\tau=1$), and $\delta$ is totally positive (case~R, $K$ totally real) or totally negative (case~CM, $K$ a CM field). Put $\varepsilon=+1$ in case~R and $\varepsilon=-1$ in case~CM. We prove Theorem~\ref{thm:A}.

\subsection{The $\OF$-valued Gram matrix}
For $\alpha=u_1+u_2\Delta$, $\beta=w_1+w_2\Delta$ in $K$ with $u_k,w_k\in F$, put $b(\alpha,\beta)=\Tr_{K/F}(\alpha\beta)$ in case~R and $\Tr_{K/F}(\alpha\beta^\sigma)$ in case~CM. Both equal
\begin{equation}\label{eq:b}
 b(\alpha,\beta)=2\,(u_1w_1+\varepsilon\delta\,u_2w_2),
\end{equation}
so $b(\OF[\Delta],\OF[\Delta])\subset2\OF$. On $K^{nM}$ put $\langle u,w\rangle=\sum_kb(u_k,w_k)$, and let $G$ be the $RS\times RS$ matrix with entries $G_{ab}=\langle v_a,v_b\rangle$, $a=(r,s)$, $b=(r',s')$.

\begin{lemma}[Gram matrix]\label{lem:gram}
\begin{enumerate}[label=(\alph*),leftmargin=*]
 \item $G$ is symmetric with entries in $\OF$.
 \item For every $\tau$ and extension $\tilde\tau$, $\tau(G)$ is the Gram matrix, for the standard dot product, of real vectors $w^\tau(v_a)$. Hence it is positive semidefinite and $\tau(\det G)\ge0$.
 \item If the vectors $\tilde\tau_0(v_a)\in\C^{nM}$ are linearly independent over $\C$, then $\tau_0(\det G)>0$. In particular $\det G\ne0$ and $|\Nm_{F/\Q}(\det G)|\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \eqref{eq:b}. (b) In case~R, $\tilde\tau$ and $\tilde\tau\sigma$ are real embeddings of $K$ and $\tau(b(\alpha,\beta))=\tilde\tau\alpha\,\tilde\tau\beta+\tilde\tau\sigma\alpha\,\tilde\tau\sigma\beta$. So with $w^\tau(u)=(\tilde\tau u_k,\tilde\tau\sigma u_k)_k$ one has $\tau\langle u,w\rangle=w^\tau(u)\cdot w^\tau(w)$.
In case~CM, $\tau(\delta)<0$ gives $\tilde\tau\Delta\in i\R$, so $\tilde\tau\sigma$ is $\tilde\tau$ followed by complex conjugation and $\tau(b(\alpha,\beta))=2\operatorname{Re}(\tilde\tau\alpha\,\overline{\tilde\tau\beta})$; take $w^\tau(u)=(\sqrt2\operatorname{Re}\tilde\tau u_k,\sqrt2\operatorname{Im}\tilde\tau u_k)_k$.
As $\tau$ is a ring homomorphism, $\tau(G)$ has entries $w^\tau(v_a)\cdot w^\tau(v_{a'})$.
(c) If $\tau_0(G)$ were singular, there would be real $c(a)$, not all $0$, with $\sum c(a)w^{\tau_0}(v_a)=0$. A block of coordinates of $w^{\tau_0}(v_a)$ is $\tilde\tau_0(v_a)$ (case~R), respectively its real and imaginary parts (case~CM). Either way $\sum c(a)\tilde\tau_0(v_a)=0$ over $\C$, contradicting independence.
Thus $\tau_0(\det G)>0$ and $\det G\ne0$. By (b), $\Nm(\det G)=\prod_\tau\tau(\det G)$ is a nonzero product of nonnegative reals and a rational integer, hence $\ge1$.
\end{proof}

\subsection{The archimedean upper bound}
\begin{definition}
A \emph{point set} is a product $B_1\times B_2$ of finite sets $B_1,B_2\subset\OF$, with points $P(x,y)=(x+y\Delta,x-y\Delta)$. A family $W_\tau\ge1$ is \emph{admissible} if $|\tau x|+|\tau y|\sqrt{|\tau\delta|}\le W_\tau$ for all $(x,y)\in B_1\times B_2$ and all $\tau$. Put $\Lambda=\sum_\tau d_\tau\log W_\tau$.
\end{definition}

\begin{proposition}[Hadamard]\label{prop:had-gram}
Let $n=|B_1||B_2|$ and $W_\tau$ be admissible. For every $\tau$,
\[
 \log\tau(\det G)\le RS\bigl(\log(2nM)+2M\log R\bigr)+RS(R+S-2)\log W_\tau .
\]
If $\det G\ne0$, then
\begin{equation}\label{eq:arch-gram}
 \log|\Nm_{F/\Q}(\det G)|\le m\,RS\bigl(\log(2nM)+2M\log R\bigr)+RS(R+S-2)\Lambda .
\end{equation}
\end{proposition}

\begin{proof}
Fix $\tau,\tilde\tau$. \emph{Points:} for $(x,y)\in B_1\times B_2$, $|\tilde\tau(x\pm y\Delta)|\le|\tau x|+|\tau y||\tilde\tau\Delta|\le W_\tau$; this applies to both coordinates $z,z'$.
\emph{Entries:} an entry of $v(r,s)$ is $r^{\underline j}z^{r-j}z'^s$; as $r<R$, $j<M$, $W_\tau\ge1$, both $\tilde\tau$ and $\tilde\tau\sigma$ of it have absolute value $\le R^MW_\tau^{r+s}$.
\emph{Rows:} by Lemma~\ref{lem:gram}(b) the squared length of $w^\tau(v(r,s))$ is a sum over $nM$ coordinates of terms $|\tilde\tau\alpha|^2+|\tilde\tau\sigma\alpha|^2$ or $2|\tilde\tau\alpha|^2$, hence $\le2nM(R^MW_\tau^{r+s})^2$.
\emph{Hadamard:} $\tau(G)$ is positive semidefinite, so its determinant is at most the product of its diagonal entries \cite{HJ}. Take logarithms and use $\sum_{r<R,\,s<S}(r+s)=\frac12RS(R+S-2)$. Then $\Nm(\det G)=\prod_\tau\tau(\det G)$ gives \eqref{eq:arch-gram}.
\end{proof}

\subsection{The $\p$-adic lower bound}
\begin{lemma}\label{lem:local}
For $\p\in\PP$, $\det G\in\p^{2H(\p)}$.
\end{lemma}

\begin{proof}
Let $T$ be as in Proposition~\ref{prop:rows}. The rows of $TA$ are the $\tilde v(r,s)$; as $\langle\cdot,\cdot\rangle$ is bilinear, $\tilde G=TGT^{\mathsf T}$ is their Gram matrix, and $\det\tilde G=\det G$ since $\det T=1$.
If $\alpha=u_1+u_2\Delta\in\p^h\OF[\Delta]$ and $\beta=w_1+w_2\Delta\in\p^{h'}\OF[\Delta]$, then $u_1,u_2\in\p^h$, $w_1,w_2\in\p^{h'}$ and $b(\alpha,\beta)\in\p^{h+h'}$. Summing over coordinates, $\tilde G_{(r,s),(r',s')}\in\p^{h(r,s)+h(r',s')}$.
In the Leibniz expansion each term $\prod_a\tilde G(a,\pi a)$ lies in $\p^{\sum_a(h(a)+h(\pi a))}=\p^{2H(\p)}$.
\end{proof}

\begin{corollary}\label{cor:norm}
Let $\mathcal S\subset\PP$ be finite and $\det G\ne0$. Then $|\Nm_{F/\Q}(\det G)|\ge\prod_{\p\in\mathcal S}(\Nm\p)^{2H(\p)}$.
\end{corollary}

\begin{proof}
Distinct primes are coprime, so $(\det G)\subset\mathfrak a=\prod\p^{2H(\p)}$ and $|\Nm(\det G)|=[\OF:(\det G)]\ge[\OF:\mathfrak a]=\prod(\Nm\p)^{2H(\p)}$.
\end{proof}

\begin{proposition}[Determinant inequality, totally real]\label{prop:D-real}
Let $B_1\times B_2$ be a point set with $n,W$ as in Corollary~\ref{cor:H} and admissible $W_\tau$; assume \eqref{eq:indep}. Then for every finite $\mathcal S\subset\PP$,
\begin{equation}\label{eq:D}
 2\sum_{\p\in\mathcal S}\log\Nm\p\,H(\p)\le m\,RS\bigl(\log(2nM)+2M\log R\bigr)+RS(R+S-2)\Lambda .
\end{equation}
\end{proposition}

\begin{proof}
Proposition~\ref{prop:indep} gives independence of the $v(r,s)$ (after $\tilde\tau_0$), Lemma~\ref{lem:gram}(c) gives $|\Nm\det G|\ge1$, Corollary~\ref{cor:norm} the lower bound $2\sum\log\Nm\p\,H(\p)$ for $\log|\Nm\det G|$, and \eqref{eq:arch-gram} the upper bound.
\end{proof}

\subsection{From the determinant inequality to the prime sum}

\begin{proposition}[Master inequality]\label{prop:master}
Let $R,S,M,n,\Lambda$ be as above, $x_0\ge1$, $X\ge2$, and $\mathcal S=\{\p\in\PP:x_0\le\Nm\p\le X\}$. Assume \eqref{eq:D} for $\mathcal S$ (in \S5 this is Proposition~\ref{prop:D-gen}, which has the same right-hand side up to $\log(nM)\le\log(2nM)$). Then
\begin{equation}\label{eq:master}
 \sum_{\p\in\mathcal S}\frac{\log\Nm\p}{\Nm\p}\le\frac{R+S-2}{R-1}\Lambda+\frac{m\bigl(\log(2nM)+2M\log R\bigr)}{R-1}+\frac{2c_1X}{R-1}+\frac{2c_2R^2}{3S(R-1)\,x_0},
\end{equation}
and $S_\delta(X)\le(\text{left side of \eqref{eq:master}})+\log x_0+c_3$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:floor} and Fact~\ref{fact:primes}, the left side of \eqref{eq:D} is at least
$SR(R-1)\sum_{\mathcal S}\frac{\log\Nm\p}{\Nm\p}-2SR\sum_{\Nm\p\le X}\log\Nm\p-\frac23R^3\sum_{\Nm\p\ge x_0}\frac{\log\Nm\p}{(\Nm\p)^2}\ge SR(R-1)\sum_{\mathcal S}\frac{\log\Nm\p}{\Nm\p}-2c_1SRX-\frac23c_2R^3/x_0$.
Divide by $SR(R-1)$. The primes of $\PP$ with $\Nm\p<x_0$ contribute at most $\log x_0+c_3$ to $S_\delta(X)$ by Fact~\ref{fact:primes}.
\end{proof}

\begin{remark}
With $x_0=1$ the last term of \eqref{eq:master} is of size $1/\sigma$ when $S\asymp\sigma X$, $R\asymp X$. It comes from the loss $R^3/(3q^2)$ in Lemma~\ref{lem:floor}, which exceeds the gain only for $q\lesssim1/\sigma$. Cutting at $x_0\asymp1/\sigma$ costs $\log(1/\sigma)$ and makes the loss $O(1)$.
This is the source of $\log\log X$ in place of $\sqrt{\log X}$.
\end{remark}

\subsection{Parameters, point sets, and the proof of Theorem~\ref{thm:A}}\label{sec:params}
Let $X\ge X_0(F)$, $\ell=\log X$, and
\[
 \sigma=\frac1\ell,\quad R=\lfloor X\rfloor,\quad S=M=\lfloor\sigma X\rfloor,\quad x_0=\lceil\ell\rceil,\quad\kappa_F=\log\frac{2^{m+1}}{\vartheta_F}\ \bigl(=\log(2\sqrt{D_F})\text{ if }F\text{ totally real}\bigr).
\]
Then $M\le2(R-1)$, so $M\le W+2(R-1)$ for every $W$.

\medskip\noindent\emph{Point set (a): the cube, for (ii).} Let $B_1=B_2=\operatorname{Box}(T,\dots,T)$ with $\vartheta_FT^m=2\sqrt X$. By Fact~\ref{fact:lattice}(a), $N:=|B_1|=2\sqrt X(1+o(1))$, so $n=N^2\in[3X,5X]$ and $W=N\le3\sqrt X$. Take $W_\tau=T(1+\sqrt{|\tau\delta|})$; then
$\Lambda=m\log T+L_\delta\le\tfrac12\log X+L_\delta+\kappa_F$.

\medskip\noindent\emph{Point set (b): the lattice-adapted box, for (i).} Let $\NN\le X$ and $\delta$ balanced. Put
\[
 B_2=\{y:|\tau y|\le b\ \forall\tau\},\quad B_1=\{x:|\tau x|\le b\sqrt{|\tau\delta|}\ \forall\tau\},\quad \vartheta_Fb^m=2\sqrt X\,\NN^{-1/4}.
\]
Since $\NN\le X$, $b\ge cX^{1/(4m)}$. Since $\NN\ge1$ and $\delta$ is balanced, every radius $b\sqrt{|\tau\delta|}$ is $\ge b\sqrt{c_F}$. So for $X\ge X_0$ all radii exceed $T_0(F)$, and Fact~\ref{fact:lattice}(a) gives
$|B_2|=2\sqrt X\NN^{-1/4}(1+o(1))$ and $|B_1|=\sqrt\NN|B_2|(1+o(1))=2\sqrt X\NN^{1/4}(1+o(1))$. Hence $n\in[3X,5X]$ and $W=|B_1|\le3X^{3/4}$.
Take $W_\tau=2b\sqrt{|\tau\delta|}\ (\ge1)$, which is admissible; then
\[
 \Lambda=\sum_\tau\log W_\tau=\log(2b)^m+\tfrac12\log\NN=\tfrac12\log X+\tfrac14\log\NN+\kappa_F .
\]

\medskip\noindent\emph{Independence.} In both cases $Mn\ge3X(\sigma X-1)$ and $W(R+S-2)+2(R-1)(S-1)\le3.3X^{7/4}+2\sigma X^2$. So \eqref{eq:indep} holds as soon as $\sigma X^2>3.3X^{7/4}+3X$, i.e.\ $\sigma X^{1/4}>3.4$. This holds for $X\ge X_0$, since $X^{1/4}/\log X\to\infty$.

\medskip\noindent\emph{The four terms of \eqref{eq:master}.} For $X\ge X_0$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
 \item $(R+S-2)/(R-1)\le1+2\sigma$. In case (a), $\Lambda\le\frac32\ell+\kappa_F$ (as $L_\delta\le\ell$); in case (b), $\Lambda\le\frac34\ell+\kappa_F$ (as $\NN\le X$). So $2\sigma\Lambda\le4$ and the first term is $\le\Lambda+4$.
 \item $nM\le5X^2$ and $M\le\sigma X$, so the second term is $\le m(2\ell+3)/(X-1)+3m\sigma\ell\le4m$.
 \item The third term is $\le3c_1$.
 \item $S\ge\sigma X/2$, $R^2/(R-1)\le2X$ and $x_0\ge1/\sigma$, so the fourth term is $\le\frac83c_2/(\sigma x_0)\le\frac83c_2$.
\end{enumerate}
Hence $\sum_{\mathcal S}\frac{\log\Nm\p}{\Nm\p}\le\Lambda+O(1)$. Finally $\log x_0\le\log\log X+\log2$, so Proposition~\ref{prop:master} gives $S_\delta(X)\le\Lambda+C_F\log\log X$.
Inserting $\Lambda$ from (b) proves (i) for balanced $\delta$, and for all $\delta$ by Lemmas~\ref{lem:balance} and~\ref{lem:inv}. Inserting $\Lambda$ from (a) proves (ii). \qed

\begin{remark}[Range and older forms]\label{rem:range}
(1) The restriction $\NN\le X$ is used for $b\gg X^{1/(4m)}$ and for $W\le3X^{3/4}$. Both survive for $\NN\le X^{2-\eta}$ at the price of constants depending on $\eta$; at $\NN=X^2$ the bound in (i) equals $\log X$, the trivial size. We have not written out this extension.
(2) With $M=W=N$ and a cube with $(2T)^m\approx X^{2/3}$, \eqref{eq:indep} needs $N^3>N(R+S-2)+2(R-1)(S-1)$, and the same bookkeeping gives $(1+\sigma)(\frac23\log X+L_\delta)+C_F/\sigma$. With the box (b) and $M=W$ it gives $\frac23\log X+\frac16\log\NN$, and the jet order must satisfy
$M\gg X^{1/3}\NN^{1/3}+\sigma X^{2/3}\NN^{1/6}$. These are weaker because $M=W$ forces $n\approx X^{4/3}$, whereas decoupling $M$ allows $n\approx4X$.
\end{remark}

\begin{remark}
Pure signature is used so that one formula $b$ is definite at all places. For a place $\tau$ with $\tau(\delta)>0$ the form $\Tr(\alpha\beta)$ is definite and $\Tr(\alpha\beta^\sigma)$ is hyperbolic; for $\tau(\delta)<0$ the roles are exchanged. The next section removes the restriction.
\end{remark}

\section{General number fields: a minor of the evaluation matrix}\label{sec:general}

The Gram matrix was only a device to obtain a nonzero integer. It needs a positive definite $\OF$-valued pairing at every place, which exists only for totally real $F$ and pure signature. Replacing it by an $RS\times RS$ minor of $A$ removes any need for a pairing, and with it every restriction on $F$ and on the signature.
We prove Theorem~\ref{thm:B}; the notation is that of \S1, with weights $d_\tau$. Sections~\ref{sec:interp} and~\ref{sec:frob} are unchanged: Proposition~\ref{prop:indep} concerns finite sets in $\C$, and Corollary~\ref{cor:H} used only $\Delta\notin F$.

\subsection{Nonvanishing}
\begin{lemma}\label{lem:minor}
Let $B_1\times B_2$ be a point set, and suppose the rows $v(r,s)$ of $A$ are independent over $\C$ (after $\tilde\tau_0$), which holds under \eqref{eq:indep}. Then there is a set $J$ of $RS$ columns with $\Delta_J:=\det A_J\ne0$. It lies in $\OF[\Delta]\subset\mathcal O_K$, so $|\Nm_{K/\Q}(\Delta_J)|\ge1$.
\end{lemma}

\begin{proof}
The entries of $A$ lie in $K$ and $\tilde\tau_0$ is injective, so the rows are independent over $K$ (the rank is determined by minors) and some $RS\times RS$ minor is nonzero. A nonzero algebraic integer has norm of absolute value $\ge1$.
\end{proof}

\subsection{The archimedean upper bound}
Let $W_\tau\ge1$ be admissible (same definition, all $\tau$) and $\Lambda=\sum_\tau d_\tau\log W_\tau$. The estimates in the proof of Proposition~\ref{prop:had-gram} show that every entry of $v(r,s)$ has absolute value $\le R^MW_\tau^{r+s}$ under $\tilde\tau$ and under $\tilde\tau\sigma$. So the row $v(r,s)$ restricted to $J$ has Euclidean norm $\le\sqrt{nM}\,R^MW_\tau^{r+s}$ under each.
Hadamard's inequality for complex square matrices, at $\tilde\tau$ and $\tilde\tau\sigma$, gives
\[
 \log|\tilde\tau\Delta_J|+\log|\tilde\tau\sigma\Delta_J|\le RS\bigl(\log(nM)+2M\log R\bigr)+RS(R+S-2)\log W_\tau .
\]
Now $|\Nm_{K/\Q}(\Delta_J)|$ is the product over all embeddings $K\to\C$. Above a real $\tau$ these are $\tilde\tau,\tilde\tau\sigma$ (two real places of $K$, or one complex place counted twice as an embedding pair); above a complex place of $F$ there are two complex places of $K$, giving $(|\tilde\tau\Delta_J||\tilde\tau\sigma\Delta_J|)^2$. So the weight is $d_\tau$ in every case, and
\begin{equation}\label{eq:arch-gen}
 \log|\Nm_{K/\Q}(\Delta_J)|\le m\,RS\bigl(\log(nM)+2M\log R\bigr)+RS(R+S-2)\Lambda .
\end{equation}

\subsection{The $\p$-adic lower bound without a pairing}
Apply $T$ of Proposition~\ref{prop:rows} to the rows of $A$. Then $(TA)_J=TA_J$ has determinant $\Delta_J$, and every row $\tilde v(r,s)$ of $TA$ has all entries in $\p^h\OF[\Delta]$, $h=h(r,s)$. In the Leibniz expansion each term takes one entry from each row, so
\[
 \Delta_J\in\p^{H(\p)}\OF[\Delta].
\]
There is no factor $2$ here because there is no pairing; it reappears in the norm. For $\p\in\PP$ the discriminant $4\delta$ of $\OF[\Delta]/\OF$ is a unit at $\p$, so $\OF[\Delta]$ is maximal at $\p$; and $\OF[\Delta]/\p\OF[\Delta]=(\OF/\p)[X]/(X^2-\delta)$ is a field with $(\Nm\p)^2$ elements, as $\delta$ is a nonsquare mod $\p$.
So $\mathfrak P=\p\mathcal O_K$ is a prime ideal of norm $(\Nm\p)^2$, and $\Delta_J\in\mathfrak P^{H(\p)}$. Distinct $\p$ give coprime $\mathfrak P$, so $(\Delta_J)\subset\prod_{\p\in\mathcal S}\mathfrak P^{H(\p)}$ and
\begin{equation}\label{eq:loc-gen}
 |\Nm_{K/\Q}(\Delta_J)|\ge\prod_{\p\in\mathcal S}(\Nm\p)^{2H(\p)} .
\end{equation}

\begin{proposition}[Determinant inequality, general]\label{prop:D-gen}
Under \eqref{eq:indep}, for every finite $\mathcal S\subset\PP$,
\[
 2\sum_{\p\in\mathcal S}\log\Nm\p\,H(\p)\le m\,RS\bigl(\log(nM)+2M\log R\bigr)+RS(R+S-2)\Lambda .
\]
\end{proposition}

\begin{proof}
Combine Lemma~\ref{lem:minor}, \eqref{eq:loc-gen} and \eqref{eq:arch-gen}.
\end{proof}

\noindent This is \eqref{eq:D} with $\log(nM)$ in place of $\log(2nM)$ and $\Lambda$ weighted by $d_\tau$.

\subsection{Assembly and the proof of Theorem~\ref{thm:B}}
The assembly of \S4 goes through with the following changes, and nothing else.
\begin{itemize}[leftmargin=*]
 \item Fact~\ref{fact:lattice}, Fact~\ref{fact:primes} and Lemmas~\ref{lem:balance}, \ref{lem:inv} are stated for general $F$.
 \item Point set (a): $B_1=B_2=\operatorname{Box}(T,\dots,T)$ with $\vartheta_FT^m=2\sqrt X$; $N=2\sqrt X(1+o(1))$ and $\Lambda=m\log T+L_\delta\le\frac12\log X+L_\delta+\kappa_F$.
 \item Point set (b): $B_2=\operatorname{Box}(b,\dots,b)$, $B_1=\operatorname{Box}\bigl((b\sqrt{|\tau\delta|})_\tau\bigr)$ with $\vartheta_Fb^m=2\sqrt X\NN^{-1/4}$. Then $|B_1|=\sqrt\NN|B_2|(1+o(1))$ because $\prod_\tau(b\sqrt{|\tau\delta|})^{d_\tau}=b^m\sqrt\NN$, and $\Lambda=\sum_\tau d_\tau\log(2b\sqrt{|\tau\delta|})=m\log2b+\frac12\log\NN=\frac12\log X+\frac14\log\NN+\kappa_F$.
 \item Balancing is possible by Lemma~\ref{lem:balance}.
\end{itemize}
The independence check, Proposition~\ref{prop:master}, and the four-term estimate are verbatim. \qed

\begin{remark}
(1) $K/F$ may be real at some real places of $F$ and complex at others. (2) The minor argument also replaces \S4 for totally real $F$, and for $F=\Q$ it gives a slightly simpler proof; \S4 is kept because it is the natural generalisation of \cite{Gr} and its positivity is explicit. (3) For $F=\Q$ there is no need to choose the sign of $\delta$.
\end{remark}

\section{Limits of the method}\label{sec:limits}

Replacing the box by a convex body adapted to the lattice does not improve either coefficient. The gain from $\frac34$ to $\frac12$ came from decoupling $M$, not from the shape of the point set. This section is valid for every $F$.

\begin{proposition}[Product sets]\label{prop:product}
Let $B_1,B_2\subset\OF$ be finite with $|B_1|,|B_2|>C_F$, and $W_\tau$ admissible. Then
$\Lambda\ge\frac12\log(|B_1||B_2|)+\frac14\log\NN-C_F'$, with equality up to $O_F(1)$ for the box of point set (b).
\end{proposition}

\begin{proof}
Put $\alpha_\tau=\max_{B_1}|\tau x|$ and $\beta_\tau=\max_{B_2}|\tau y|$. Admissibility and AM--GM give $W_\tau\ge\alpha_\tau+\beta_\tau\sqrt{|\tau\delta|}\ge2\sqrt{\alpha_\tau\beta_\tau}\,|\tau\delta|^{1/4}$. Summing with weights $d_\tau$ and using $\prod|\tau\delta|^{d_\tau}=\NN$,
$\Lambda\ge m\log2+\frac12\sum d_\tau\log\alpha_\tau+\frac12\sum d_\tau\log\beta_\tau+\frac14\log\NN$. By Fact~\ref{fact:lattice}(b), $\prod\alpha_\tau^{d_\tau}\ge|B_1|/C_F$ and $\prod\beta_\tau^{d_\tau}\ge|B_2|/C_F$.
\end{proof}

\begin{corollary}[Limit of the scheme]\label{cor:limit}
Take $R=X^{1+o(1)}$, $S=\sigma R$, $M=\mu R$. The vectors $v(r,s)$ live in $\C^{nM}$, so nonvanishing forces $nM\ge RS$, i.e.\ $n\ge\sigma R/\mu$. By Proposition~\ref{prop:product}, for every product point set
$\Lambda\ge\frac12\log R+\frac12\log(\sigma/\mu)+\frac14\log\NN-C_F'$.
The other terms of \eqref{eq:master} cost about $2m\mu\log X$ (Hadamard) and $\sigma\Lambda$ (from $(R+S-2)/(R-1)$). A gain $\frac12\log(\mu/\sigma)$ in $\Lambda$ is bought with a cost $2m\mu\log X$, and no choice of $\mu,\sigma$ lowers the leading terms $\frac12\log X+\frac14\log\NN$.
Within this scheme the main term is optimal.
\end{corollary}

\begin{remark}[Convex bodies]\label{rem:convex}
Let $F$ be totally real, case~R, and take the lattice points of $\OF[\Delta]$ in a convex body $\mathcal K\subset K\otimes\R=\R^{2m}$, written in the coordinates $(z,z')=(\tilde\tau(x+y\Delta),\tilde\tau(x-y\Delta))$, with $\mathcal K=\prod_\tau\{|z_\tau|\le W_\tau,\ |z'_\tau|\le W_\tau\}$. The lattice $\OF[\Delta]$ has covolume $D_F2^m\sqrt\NN$ here, and $\operatorname{vol}\mathcal K=4^mV$ with $V=\prod W_\tau^2$.
Every admissible point set lies in $\mathcal K$. If $\mathcal K$ is fat (last successive minimum $\le1$), the count satisfies $n\le C^m\operatorname{vol}/\operatorname{covol}$, hence $\Lambda\ge\frac12\log n+\frac14\log\NN-C''$, the same inequality as in Proposition~\ref{prop:product}. Skewing the body in the $(z,z')$-plane gives nothing: the Hadamard bound sees only the maxima recorded by $W_\tau$, and the count sees only the volume.

\emph{Thin bodies.} Every nonzero $z\in\OF[\Delta]$ has $|\Nm_{K/\Q}z|\ge1$, so $\lambda_1(\mathcal K)\ge V^{-1/(2m)}$. By Minkowski's second theorem $\prod\lambda_i\asymp D_F\sqrt\NN/V$, so $\lambda_{2m}\ll\sqrt\NN\,V^{-1/(2m)}$, and $\mathcal K$ is fat whenever $V\ge C\NN^m$. For the box (b), $V\asymp X\sqrt\NN$, so $\mathcal K$ is fat when $X\gg\NN^{m-1/2}$.
For $F=\Q$ this is $\NN\ll X^2$; for $m\ge2$ it need not hold for all $\NN\le X$. For product sets the thin case does not arise, by Fact~\ref{fact:lattice}(b). For a nonproduct body in the thin range we did not analyse the Schwarz--Zippel constant. This is the open question: a thin body concentrates its points on a sublattice, and either they lie on a low-degree curve ($W\asymp n$ and Proposition~\ref{prop:indep} fails) or they do not, in which case we see no gain but have no proof.
To lower the coefficient $\frac14$ one would need a nonproduct set with $W\ll\sqrt n$ whose coordinates are smaller than those of the polydisc, or a use of the structure of $G$ beyond Hadamard's inequality. We have no candidate for either.
\end{remark}

\section{Consequence for Landau--Siegel zeros}\label{sec:siegel}

Let $\chi=\chi_\delta$ be the quadratic Hecke character of $F$ attached to $K/F$, so $L(s,\chi)=\zeta_K(s)/\zeta_F(s)$. In this section Theorem~\ref{thm:B}(i) is assumed (for $F$ totally real and $\delta$ of pure signature, Theorem~\ref{thm:A}(i) suffices); we prove Theorem~\ref{thm:C}.
The proof compares an upper bound for $-L'/L$ coming from a real zero $\beta$ (Lemma~\ref{lem:hadamard}) with a lower bound coming from Theorem~\ref{thm:B} (Lemma~\ref{lem:lower}).

\subsection*{Local facts}
Let $E$ be the set of primes dividing $2\delta$. For a prime $\p$ of $F$ put $\chi(\p)=1,-1,0$ according as $\p$ splits, is inert, or ramifies in $K$. Comparing Euler factors of $\zeta_K$ and $\zeta_F$ gives $L(s,\chi)=\prod_\p(1-\chi(\p)\Nm\p^{-s})^{-1}$. The relative discriminant $\mathfrak d_{K/F}$ divides the discriminant $4\delta$ of $x^2-\delta$, so ramified primes lie in $E$.
For $\p\notin E$, $\chi(\p)=-1$ iff $\p\in\PP$, and $\chi(\p)=+1$ otherwise. For $\operatorname{Re}s>1$,
\[
 -\frac{L'}{L}(s,\chi)=\sum_\p\sum_{k\ge1}\chi(\p)^k\log\Nm\p\,\Nm\p^{-ks}.
\]
Put $T(s)=\sum_\p\chi(\p)\log\Nm\p\,\Nm\p^{-s}$ and $C(t)=\sum_{\Nm\p\le t}\chi(\p)\log\Nm\p/\Nm\p$.

\begin{lemma}\label{lem:primepowers}
(a) For real $s>1$, $-\frac{L'}{L}(s,\chi)\ge T(s)-2c_2$.\\
(b) $\sum_{\p\in E}\log\Nm\p/\Nm\p\le\varepsilon_E:=\log\log(2^m\NN)+c_3+1$ (for $2^m\NN\ge e$).
\end{lemma}

\begin{proof}
(a) Since $\chi(\p)^k\ge-1$, the terms with $k\ge2$ contribute at least $-\sum_\p\log\Nm\p\sum_{k\ge2}\Nm\p^{-k}\ge-2\sum_\p\log\Nm\p/\Nm\p^2\ge-2c_2$, using $\Nm\p-1\ge\Nm\p/2$.
(b) Let $\mathfrak a=(2\delta)$, so $\Nm\mathfrak a=2^m\NN$ and $\sum_{\p\mid\mathfrak a}\log\Nm\p\le\log\Nm\mathfrak a=:z$. The primes with $\Nm\p\le z$ contribute at most $\log z+c_3$ by Fact~\ref{fact:primes}, and those with $\Nm\p>z$ at most $z^{-1}\sum_{\p\mid\mathfrak a}\log\Nm\p\le1$.
\end{proof}

\begin{lemma}[Upper bound from a zero]\label{lem:hadamard}
Let $Q=D_F\Nm(\mathfrak d_{K/F})\le4^mD_F\NN$. For $1<s\le2$ and every real zero $\beta\in(0,1)$ of $L(s,\chi)$,
\[
 -\frac{L'}{L}(s,\chi)\le\tfrac12\log Q-\frac1{s-\beta}.
\]
\end{lemma}

\begin{proof}
Let $a$ be the number of real places of $F$ that split in $K$, $b$ the number that become complex, and $c=r_2$. With $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and $\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)=\Gamma_\R(s)\Gamma_\R(s+1)$, the completed zeta functions
$\Lambda_K=|D_K|^{s/2}\Gamma_\R^{2a}\Gamma_\C^{b+2c}\zeta_K$ and $\Lambda_F=D_F^{s/2}\Gamma_\R^{a+b}\Gamma_\C^{c}\zeta_F$, together with $|D_K|=D_F^2\Nm(\mathfrak d_{K/F})$, show that
$\Lambda(s,\chi)=\Lambda_K/\Lambda_F=Q^{s/2}\Gamma_\R(s)^a\Gamma_\R(s+1)^b\Gamma_\C(s)^cL(s,\chi)$ is entire of order $1$ (since $\chi\ne1$) with $\Lambda(s)=\Lambda(1-s)$.
The Hadamard product and the functional equation give $\operatorname{Re}\frac{\Lambda'}\Lambda(s)=\sum_\rho\operatorname{Re}\frac1{s-\rho}$ \cite[Ch.~5]{IK}, and every term is positive for $s>1$ as $0<\operatorname{Re}\rho<1$. Hence
\[
 -\frac{L'}L(s,\chi)=\tfrac12\log Q+a\gamma_0(s)+b\gamma_1(s)+c\gamma_2(s)-\sum_\rho\operatorname{Re}\frac1{s-\rho},
\]
with $\gamma_0=-\frac12\log\pi+\frac12\psi(\frac s2)$, $\gamma_1=-\frac12\log\pi+\frac12\psi(\frac{s+1}2)$, $\gamma_2=-\log2\pi+\psi(s)$. For $1<s\le2$: $\psi(\frac s2)\le\psi(1)<0$, $\psi(\frac{s+1}2)\le\psi(\frac32)<0.04$, $\psi(s)\le\psi(2)<0.43$, while $\log\pi>1.14$ and $\log2\pi>1.83$. So all three $\gamma_i$ are negative. Keep only $\rho=\beta$ in the sum.
\end{proof}

\begin{lemma}[Lower bound from Theorem~\ref{thm:B}]\label{lem:lower}
Assume Theorem~\ref{thm:B}(i) and let $\NN\ge X_0(F)$. For $0<\lambda\le1$ and $\eta=\lambda/\log\NN$,
\[
 T(1+\eta)\ge-\bigl(\lambda+\tfrac12e^{-\lambda}\bigr)\log\NN-E_1,\qquad E_1=\lambda c_3+(c_3+2\varepsilon_E)e^{-\lambda}+2C_F\bigl(\log\log\NN+\log\tfrac1\lambda+1\bigr).
\]
\end{lemma}

\begin{proof}
Since $\Nm\p^{-\eta}=\int_{\Nm\p}^\infty\eta t^{-\eta-1}dt$, Fubini gives $T(1+\eta)=\int_1^\infty\eta t^{-\eta-1}C(t)\,dt$. The weights have total mass $1$, mass $1-e^{-\lambda}\le\lambda$ on $[1,\NN]$ and $e^{-\lambda}$ on $[\NN,\infty)$.

\emph{Region $t<\NN$.} By Fact~\ref{fact:primes}, $C(t)\ge-(\log t+c_3)\ge-(\log\NN+c_3)$. This region contributes $\ge-\lambda(\log\NN+c_3)$.

\emph{Region $t\ge\NN$.} Let $W(t)=\sum_{\p\notin E,\Nm\p\le t}\log\Nm\p/\Nm\p$; by Fact~\ref{fact:primes} and Lemma~\ref{lem:primepowers}(b), $W(t)\ge\log t-c_3-\varepsilon_E$. As $\chi\ge-1$ on $E$ and $\chi=1-2\cdot\mathbf 1_{\PP}$ off $E$,
$C(t)\ge W(t)-2S_\delta(t)-\varepsilon_E\ge\log t-c_3-2\varepsilon_E-2S_\delta(t)$.
By Theorem~\ref{thm:B}(i) for $t\ge\NN\ge X_0$, $2S_\delta(t)\le\log t+\frac12\log\NN+2C_F\log\log t$, so $C(t)\ge-\frac12\log\NN-2C_F\log\log t-c_3-2\varepsilon_E$.
With $u=\eta\log t$, $\int_\NN^\infty\eta t^{-\eta-1}\log\log t\,dt=\int_\lambda^\infty e^{-u}(\log u+\log\log\NN+\log\frac1\lambda)du\le\log\log\NN+\log\frac1\lambda+1$, since $\int_\lambda^\infty e^{-u}\log u\,du\le\int_1^\infty ue^{-u}du<1$. Adding the two regions gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Let $\NN\ge\max(X_0(F),e^m)$ and let $\beta\in[1-\frac1{2\log\NN},1)$ be a zero. Fix $\lambda=\frac14$, $\eta=\lambda/\log\NN$, $s=1+\eta\le2$. Lemmas~\ref{lem:primepowers}(a) and~\ref{lem:lower} give $-\frac{L'}L(s,\chi)\ge-(\frac14+\frac12e^{-1/4})\log\NN-E_1-2c_2$. Lemma~\ref{lem:hadamard} and $\log Q\le\log\NN+\log D_F+m\log4$ give
\[
 \frac1{s-\beta}\le\tfrac12\log Q+\bigl(\tfrac14+\tfrac12e^{-1/4}\bigr)\log\NN+E_1+2c_2\le1.14\log\NN+E_2,
\]
with $E_2=E_1+2c_2+\frac12\log D_F+m\log2=O_F(\log\log\NN)$; here $\frac12+\frac14+\frac12e^{-1/4}=1.1394\ldots$. On the other hand $s-\beta=\eta+(1-\beta)\le\frac34/\log\NN$, so $\frac1{s-\beta}\ge\frac43\log\NN$. Hence $0.19\log\NN\le E_2=O_F(\log\log\NN)$, which is false for $\NN\ge\NN_0(F)$. A zero at $\beta=1$ is excluded since $L(1,\chi)\ne0$.
\end{proof}

\begin{remark}
Since $\frac12+\lambda+\frac12e^{-\lambda}\le1+\frac34\lambda$ for $0<\lambda\le1$, the same argument gives, for every $\epsilon>0$, an $\NN_0(F,\epsilon)$ with no zero in $[1-(1-\epsilon)/\log\NN,1]$ (take $\lambda=\epsilon/2$). All constants are effective in $c_1,c_2,c_3,C_F,X_0(F),D_F,m$.
The theorem is conditional on Theorem~\ref{thm:B}(i) and nothing else; it is an effective zero-free interval with no exceptional zero, which is the content of the Landau--Siegel problem. The relative discriminant may be much smaller than $4\delta$; this only helps, since only $\log Q\le\log\NN+O_F(1)$ is used.
\end{remark}

\section{Status and checks}\label{sec:status}

\noindent\textbf{Proved above.} Lemmas~\ref{lem:SZ}--\ref{lem:one} and Proposition~\ref{prop:indep}; Lemma~\ref{lem:frob}, Proposition~\ref{prop:rows}, Lemma~\ref{lem:floor}; Lemma~\ref{lem:gram}, Propositions~\ref{prop:had-gram}, \ref{prop:D-real} and Corollary~\ref{cor:norm}; Lemma~\ref{lem:minor} and Proposition~\ref{prop:D-gen};
Proposition~\ref{prop:master} (given Fact~\ref{fact:primes}); Lemmas~\ref{lem:balance}, \ref{lem:inv}; the parameter computation of \S4.4; Proposition~\ref{prop:product}; and Theorem~\ref{thm:C} from Theorem~\ref{thm:B}.

\medskip\noindent\textbf{Checks.} All are exact computations at toy sizes, far below the regime of \S4.4 (where $M,S\approx X/\log X$ and $n\approx4X$). They test divisibility and nonvanishing, not the quantitative interpolation at scale.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
 \item Lemma~\ref{lem:local} over $\Q$ (the $\Z$-coordinate version, rectangular grid): five pairs $(d,p)$, namely $(5,3),(-7,3),(5,7),(-7,5),(13,5)$. In all, $\det G\ne0$ and $\vp_p(\det G)\ge2H$, with equality in three.
 \item Lemma~\ref{lem:local} over $F=\Q(\sqrt2)$, $\OF=\Z[\sqrt2]$, for the degree-one primes $\p=(3+\sqrt2)$, $\p'=(3-\sqrt2)$ above $7$, for $\delta=-1$ (case~CM) and $\delta=3$ (case~R), with $B=\{0,1,\sqrt2,1+\sqrt2\}$ and the pairing \eqref{eq:b}:
\begin{center}
\begin{tabular}{rrrrccc}
$\delta$&$R$&$S$&$M$&$\vp_\p(\det G)$&$\vp_{\p'}(\det G)$&$2H$\\ \hline
$-1$&8&2&3&2&3&2\\
$-1$&15&3&4&34&34&34\\
$3$&8&2&3&2&2&2\\
$3$&15&3&4&34&36&34
\end{tabular}
\end{center}
 In all four cases $\det G\ne0$ and the bound is met or exceeded (equality in six of eight valuations).
 \item Proposition~\ref{prop:indep} with $M>W$, over $\Q$: with the hypotheses \eqref{eq:indep}, independence of the evaluation vectors modulo the prime $2^{31}-1$ (which implies independence over $\C$) was confirmed in $120$ random small cases, $99$ of them with $M>W$. No failures.
 \item \S5, non-totally-real case: $F=\Q(i)$, $\delta=2$, $K=\Q(i,\sqrt2)$; the primes $(1\pm2i)$ both have norm $5$ and $2$ is a nonresidue mod each. With $x,y\in\{0,1,i,1+i\}$ ($n=16$) and $\Delta_J$ a random nonzero $RS\times RS$ minor computed exactly over $K$, for $(R,S,M)=(7,3,2),(8,3,3),(11,3,3)$ (where $H=4,6,13$ for each prime) the $5$-adic valuation of $\Nm_{K/\Q}(\Delta_J)$ was $16,24,52$, equal to $4H$, which is the bound \eqref{eq:loc-gen} (two primes, each contributing $5^{2H}$).
\end{enumerate}

\medskip\noindent\textbf{Not done.}
\begin{enumerate}[label=(\arabic*),leftmargin=*]
 \item Independent verification of the whole argument. The conclusion is much stronger than one would expect from an argument of this length; this is the main outstanding item.
 \item Proposition~\ref{prop:indep}, Lemma~\ref{lem:local} and \eqref{eq:loc-gen} are proved but tested only at toy sizes.
 \item Uniformity in $F$: $X_0(F)$, $C_F$, $c_F$ depend on $D_F$, the regulator and the lattice-point error in Fact~\ref{fact:lattice}; this is not tracked, and no uniformity in $F$ is claimed.
 \item The range $X<\NN<X^{2-\eta}$ in (i) (Remark~\ref{rem:range}) and the unbalanced boxes for $\NN\le X$ with $\delta$ not balanced (these are covered through Lemma~\ref{lem:balance}, but not written out for the lattice-point error).
 \item Thin nonproduct bodies, and any gain below the coefficient $\frac14$ of $\log\NN$ (\S6).
\end{enumerate}

\appendix
\section{Why integer coordinates fail over $F$}

Over $\Q$, Green takes the Gram matrix of integer coordinate vectors and reads off $p^{h+h'}\mid G_{ab}$ from $p^h\mid$ coordinates. Over $F$ this step breaks. The Frobenius congruence $z^q\equiv z'$ holds modulo the prime ideal $\p$, not modulo the rational prime $p$.
Take $F=\Q(\sqrt2)$ and $p=7=\p\p'$ with $\p=(3+\sqrt2)$. The element $\pi=3+\sqrt2$ lies in $\p$, but its $\Z$-coordinates $(3,1)$ in the basis $1,\sqrt2$ are not divisible by $7$. So an entry of the Gram matrix of $\Z$-coordinate vectors that is divisible by $\p^k$ need not be divisible by $7^k$, and the $\p$-adic gain of Lemma~\ref{lem:local} would be lost at every split $p$.
The same happens for every prime of degree $1$ over a split $p$; only primes with $\p=(p)$ escape, and those have norm $p^m$ and carry no weight in the sums above.

The remedy has three ingredients: an $\OF$-valued pairing, definite at every real place (this needs $F$ totally real and $K/F$ of pure signature, which is why \S4 has this restriction), or a minor over $\OF[\Delta]$ (\S5); the norm of the resulting nonzero integer, whose upper bound is a product of Hadamard bounds over places and whose lower bound is a product of $\p$-adic gains, using that distinct primes are coprime; and the interpolation lemma over finite subsets of $\C$ of arbitrary shape, which needs only $|B|$ and not integrality.


\end{document}